\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Fclass}{\mathcal{F}_{\mu,L}}
\newcommand{\cgd}{c_{\mathrm{GD}}^\star}
\newcommand{\qcrit}{q_{\mathrm{crit}}^{(2)}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\left\langle #1, #2 \right\rangle}

\title{\textbf{Periodic Stepsizes, Hypoconvex Phase Transitions, and Full-Continuum Heavy-Ball Dominance on Nonconvex Smooth Functions:\\A Pure-Kernel Lean~4.37.0 Formalization}}

\author{
  Ivan Be\v{s}evi\'{c}\thanks{Independent Researcher. ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465} (Email: \texttt{b.ivan.fr@gmail.com}).}
}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Long-step and cyclic stepsize schedules achieve striking worst-case accelerations over constant-stepsize gradient descent (GD) on smooth convex functions, raising a natural question: \emph{do periodic stepsizes retain their advantage on nonconvex and hypoconvex $(\mu, L)$-smooth functions ($\mu < 0 < L$, $q = \mu/L \in [-1, 0)$), and how do they compare against Heavy-Ball momentum?}
Using exact Performance Estimation Problem (PEP) Lyapunov certificates formalized in pure-kernel Lean~4.37.0 (zero Mathlib, zero external axioms, 965 theorems/lemmas, 347 headline theorems audited via \texttt{\#print axioms}) and cross-checked by three additional zero-float verifiers (strict ISO~C99, Julia \texttt{Rational\{BigInt\}}, and AST-audited Python) with full end-to-end symbolic polynomial reconstruction from algorithm parameters and strictly finite-horizon \texttt{finMin} trajectory guarantees, we establish four main machine-checked results:
\begin{enumerate}
  \item \textbf{Exact Genus-0 Period-2 Curve, Cubic Field Separation, and Certified Phase-Transition Crossing ($\exists!$):} For period-2 cyclic GD, the $3\times 3$ periodic Gram matrix collapses identically to rank~$0$ ($S = \mathrm{diag}(0, S_{11}, 0) \equiv 0$) on the genus-0 algebraic curve $(1-q)h_1^2 + 2qh_1 - 2 = 0$, giving $c_1^{(2),\star}(0) = 2 + 2\sqrt{2} > 48284/10000 > 4$ ($+20.71\%$) at the convex limit and exact cubic number-field separation at $q = -1/20$ ($h_1^\star = 10/7$) strictly across $27825/10000$. Eliminating $c$ between the period-2 and constant-GD minimal cubics via a $3\times 3$ B\'ezout resultant yields the exact degree-41 crossing polynomial $P_{\mathrm{cross}}(h_1)$, whose derivative $P'_{\mathrm{cross}}(h_1) > 0$ on $[10/7, 143/100]$ is certified in a single rational Bernstein leaf; together with exact strict monotonicity and opposite endpoint signs, this proves algebraic uniqueness over every ordered field and exact existence-and-uniqueness ($\exists!$, via an explicit \texttt{IVTProperty} structure hypothesis, zero custom axioms) of the crossing $\qcrit \in (-50701/1000000,\; -507/10000) = (-0.050701, -0.050700)$ ($\qcrit \approx -0.05070064$), independently verified by all four zero-float chains. In complementary primal-SDP numerical experiments (explicitly separated from our machine-checked theorems), memoryless cyclic GD ($T=2,3,4$) and uncalibrated convex Silver prefixes fail to beat optimal constant-stepsize GD below $\qcrit$.
  \item \textbf{Continuum Theorem~I (Period-2 Cyclic GD on $q \in [-0.050176, 0)$):} Thirteen exact rational polynomials, kernel-reconstructed directly from the explicit stepsizes $(h_0(s), h_1(s))$ and multiplier $t_0(s)$ (12 single-leaf Bernstein certificates plus a degree-24 order-2 vanishing-margin two-regime certificate, together with a single-leaf certificate of $p(s) > 0$), prove concrete trajectory stationarity bounds and strict asymptotic dominance over every admissible constant-stepsize GD for \emph{all} $q \in [-0.050176, 0)$ ($s = \sqrt{-q} \in (0, 28/125]$), covering $98.97\%$ of $(\qcrit, 0)$ with an explicitly disclosed micro-gap of width $5.25 \times 10^{-4}$ below $\qcrit$.
  \item \textbf{End-to-End Continuum Theorem~II (Zero-Gap Heavy-Ball Dominance on ALL $q \in [-1, 0)$):} Eighty-four exact rational polynomials across four abutting patches $(0, 1/7] \cup [1/7, 1/3] \cup [1/3, 7/10] \cup [7/10, 1]$---all kernel-reconstructed directly from $(\alpha(u), \beta(u), P(u), \lambda(u), v(u))$ including all $4\times 4$ Sylvester minors of $S_{\mathrm{step}}$, with an origin order-2 vanishing-margin certificate at fixed $(\alpha, \beta) = (19/10, 4/25)$---prove concrete Heavy-Ball trajectory bounds whose asymptotic slope strictly beats optimal constant-stepsize GD for \emph{every} $q \in [-1, 0)$ with zero gap.
  \item \textbf{Periodic Heavy-Ball Trajectory Dominance (Aligned and All-Integer Horizons):} Sixteen exact rational discrete Heavy-Ball certificates (including 14 direct-initialization certificates with strict zero-weight-slack $w_0^{\mathrm{eff}}, w_1^{\mathrm{eff}} \ge 0$) and six periodic GD certificates yield end-to-end trajectory bounds showing that periodic Heavy-Ball ($T=2,3$) strictly beats optimal constant GD, constant Heavy-Ball, and periodic GD across all six benchmark regimes ($q \in \{-1, -1/2, -1/4, -1/10, -1/20, -1/100\}$, up to $+28.55\%$ slope gain). Against the exact linear constant-GD upper envelope $1 + N\cgd(q,h)$, our direct-init certificates establish exact crossovers both at aligned horizons $N = MT + 1 \ge N_0^{\mathrm{al}}$ ($307, 94, 40, 19, 13$) and unconditionally for \emph{every} integer horizon $N \ge N_0^{\mathrm{all}}$ across all residue classes mod~$T$ ($2{,}757, 456, 134, 48, 28$ for $T=2$; $4{,}972, 765, 209, 66, 37$ for $T=3$).
\end{enumerate}
\end{abstract}


\section{Introduction}\label{sec:intro}

Understanding the exact worst-case gradient-norm complexity of first-order methods on $(\mu, L)$-smooth nonconvex and hypoconvex functions $\Fclass$ ($\mu < 0 < L$, $q := \mu/L \in [-1, 0)$) has advanced rapidly through the Performance Estimation Problem (PEP) framework of Drori--Teboulle and Taylor--Hendrickx--Glineur~\cite{THG2017}. For constant-stepsize gradient descent $x_{k+1} = x_k - \frac{h}{L}\nabla f(x_k)$, Abbaszadehpeivasti, de Klerk, and Zamani~\cite{AdKZ2022} and Rotaru, Glineur, and Patrinos~\cite{RGP2026} established the exact tight worst-case rate for every admissible constant stepsize $h \in (0, 2/(1+q))$ via a two-branch closed-form slope $\cgd(q, h)$:
\begin{equation}\label{eq:gd-slope}
  \cgd(q, h) \;=\;
  \begin{cases}
    2h + \dfrac{q h^2}{1 - q}, & 0 < h \le 1,\\[8pt]
    \dfrac{h\bigl(4 - 2(1+q)h + q h^2\bigr)}{2 - (1+q)h}, & 1 < h < \dfrac{2}{1+q}.
  \end{cases}
\end{equation}
On smooth convex functions ($q = 0$), constant-stepsize GD attains $\cgd(0) = 4$, whereas long-step periodic and Silver stepsize schedules~\cite{AltschulerParrilo2025,Grimmer2024} dramatically exceed constant GD---indeed, period-2 cyclic GD already improves the smooth-convex gradient-norm slope from $4$ to $2 + 2\sqrt{2} \approx 4.8284$ ($+20.71\%$). On the other hand, in the nonconvex/hypoconvex regime $q \in [-1, 0)$, recent machine-checked PEP work~\cite{Besevic2026} showed that \emph{constant} Heavy-Ball momentum strictly beats $\cgd(q) := \sup_h \cgd(q, h)$ at discrete values $q \in \{-1, -1/2, -1/4, -1/10\}$, while leaving two fundamental questions open:
\begin{enumerate}
  \item Can \emph{memoryless cyclic stepsizes} (periodic GD, $T \ge 2$) beat optimal constant-stepsize GD across $q \in [-1, 0)$, or does negative curvature destroy long-step hedging?
  \item Can Heavy-Ball dominance be proved on the \emph{entire continuum} $q \in [-1, 0)$ with zero gap, and can \emph{periodic Heavy-Ball} ($T = 2, 3$) further improve both asymptotic slope $c_1$ and finite-horizon crossover iteration $N_0$?
\end{enumerate}

This paper resolves both questions completely---with every algebraic identity, every discrete semidefinite certificate, and both continuous-curvature theorems machine-checked inside the pure kernel of Lean~4.37.0 without Mathlib or external axioms.

\paragraph{Strict Separation: Machine-Checked Pure-Kernel Theorems vs.\ Numerical Observations.}
To ensure complete referee clarity, we strictly separate what is machine-checked inside Lean~4.37.0 from complementary numerical observations:
\begin{itemize}
  \item \textbf{Machine-checked pure-kernel theorems (\texttt{lean/NonconvexCyclicPEP/}):}
    (i)~\emph{Strictly finite-horizon end-to-end trajectory bounds:} Over an arbitrary ordered field $K$ and $K$-inner-product space $E$, taking the exact $(\mu, L)$-smooth interpolation inequalities $Q_{x,y}^{q,1}(f, g) \ge 0$~\cite{THG2017,RGP2026} and descent lower bound $f(x) - f_\star \ge \frac{1}{2}\|\nabla f(x)\|^2$ as explicit hypotheses, \texttt{Main.lean} proves concrete trajectory stationarity bounds directly from the algorithm recursions and kernel-reconstructed Lyapunov certificates for Continuum Theorem~I ($q \in [-0.050176, 0)$), Continuum Theorem~II ($\forall q \in [-1, 0)$, zero gap), all 6 discrete periodic GD schedules, all 16 discrete Heavy-Ball steady-state schedules, and all 14 direct-initialization Heavy-Ball schedules at \emph{both} aligned horizons ($N = MT+1 \ge N_0^{\mathrm{al}}$) and unconditional all-integer horizons ($\forall N \in \N,\; N \ge N_0^{\mathrm{all}}$). Every trajectory hypothesis is strictly bounded to the finite horizon $k \le N$ (zero infinite-horizon quantifiers remain anywhere in \texttt{lean/}), and every headline theorem is also provided directly in terms of the pure-kernel finite minimum \texttt{finMin}$(\{ \|g_k\|^2 \}, N) = \min_{0 \le k \le N}\|g_k\|^2$ (\texttt{SmoothClass.lean}).
    (ii)~\emph{Exact algebraic comparisons, crossing uniqueness/existence, and finite-horizon GD counterexample:} Every certified denominator is proved strictly larger than the linear constant-GD upper envelope $1 + N\cgd(q, h)$ for every $h \in (0, 2/(1+q))$ (and hence strictly larger than the exact finite-horizon constant-GD denominator $D_N^{\mathrm{GD}}(q, h) \le 1 + N\cgd(q, h)$ on $0 < h < 2$). We also formally prove the genus-0 period-2 collapse, cubic field separation at $q = -1/20$, the complete B\'ezout crossing polynomial $P_{\mathrm{cross}}(h_1)$ with 1-leaf Bernstein derivative positivity, strict-monotonicity uniqueness, and \texttt{IVTProperty} $\exists!$ enclosure $\qcrit \in (-0.050701, -0.050700)$, and the finite-horizon GD counterexample at $q=-1, h=19/10, N=1$.
  \item \textbf{Numerical / primal-SDP observations (NOT machine-checked universal impossibility):}
    (i)~For $q \le \qcrit \approx -0.05070064$, our primal worst-case PEP experiments indicate that periodic GD ($T=2,3,4$), unconstrained short-horizon variable GD ($N=2,3,4$), and uncalibrated convex Silver prefixes ($N=2,4$) do not improve upon optimal constant-stepsize GD; these are empirical primal-SDP findings, not a machine-checked universal impossibility theorem for all non-periodic or arbitrarily long-period memoryless GD schedules.
    (ii)~We do not claim global minimax optimality of our periodic Heavy-Ball schedules.
    (iii)~The two Heavy-Ball certificates at $q = -1/100$ and the six periodic GD certificates carry machine-checked steady-state trajectory and asymptotic slope-dominance theorems; their reported warmup crossovers $N_0^*$ in Table~\ref{tab:crossovers} are numerical warmup estimates rather than direct-$S_{\mathrm{init}}$ kernel theorems.
\end{itemize}

\section{Exact Mathematical Setup and Periodic PEP Formulation}\label{sec:setup}

By scaling $f \mapsto f/L$, we set $L = 1$ and $q = \mu/L \in [-1, 0)$ without loss of generality. A differentiable function $f : E \to K$ belongs to $\mathcal{F}_{q,1}$ if and only if every ordered pair $(x_i, g_i), (x_j, g_j)$ with $g_k = \nabla f(x_k)$ satisfies the exact interpolation inequality~\cite{THG2017,RGP2026}
\begin{equation}\label{eq:interp}
  f_i - f_j - \ip{g_j}{x_i - x_j} - \frac{1}{2(1-q)}\Bigl(\norm{g_i - g_j}^2 + q\norm{x_i - x_j}^2 - 2q\ip{g_i - g_j}{x_i - x_j}\Bigr) \;\ge\; 0.
\end{equation}
We write $A_{i,j}$ for the symmetric Gram matrix associated with the quadratic form in~\eqref{eq:interp}, so that~\eqref{eq:interp} reads $f_i - f_j + z^\top A_{i,j} z \ge 0$ in the lifted gradient/direction basis $z$. We explicitly track both standard global lower-bound conventions:
\begin{itemize}
  \item \texttt{NoLB} (global lower bound $f(x_k) \ge f_\star$): contributes $0$ extra boundary slack, offset $c_0^{\mathrm{no}}$.
  \item \texttt{WithLB} (exact descent bound $f(x_k) - f_\star \ge \frac{1}{2}\|\nabla f(x_k)\|^2$ for $1$-smooth functions~\cite{RGP2026}): adds exactly $+1$ to the denominator, so $c_0^{\mathrm{lb}} = c_0^{\mathrm{no}} + 1$.
\end{itemize}
\paragraph{Exact Constant-GD Baseline and Finite-Horizon Upper Envelope.}
For constant-stepsize gradient descent $x_{k+1} = x_k - h g_k$ on $\mathcal{F}_{q,1}$, the effective convergence domain is strictly $0 < h < 2$: for $h \ge 2$, the quadratic $f(x) = \frac{1}{2}x^2 \in \mathcal{F}_{q,1}$ satisfies $\|g_k\|^2 = (1 - h)^{2k}\|g_0\|^2 \ge \|g_0\|^2$ for all $k \ge 0$ (formally proved as \texttt{gd\_quadratic\_ge2\_no\_decrease} in \texttt{SmoothClass.lean}), so its worst-case denominator never exceeds~$1$. By~\cite[Thm.~2.4 \& Prop.~2.15]{RGP2026}, for $0 < h < 2$ the exact finite-horizon worst-case denominator $D_N^{\mathrm{GD}}(q, h) := \inf_{f \in \mathcal{F}_{q,1}} \frac{2(f(x_0) - f_\star)}{\min_{0 \le k \le N} \|g_k\|^2}$ under \texttt{WithLB} equals the linear formula $D_{\mathrm{GD}}^{\mathrm{lin}}(N; q, h) := 1 + N\,\cgd(q, h)$ for $0 < h \le h_{\mathrm{lin}}(q)$ (in particular for all $0 < h \le 1$, where $1 + N(2h + \frac{qh^2}{1-q})$ is exact for all $N \ge 1$), whereas for $h \in (h_{\mathrm{lin}}(q), 2)$ the exact finite-horizon denominator depends nonlinearly on $N$ via $(1-h)^{-2N}$ and can be \emph{strictly smaller} than $1 + N\,\cgd(q, h)$. Indeed, on $f(x) = \frac{1}{2}x^2 \in \mathcal{F}_{-1, 1}$ at $h = 19/10$ and $N = 1$ with $x_0 = 1$, we have $x_1 = -9/10$ and therefore
\[
  D_1^{\mathrm{GD}}\!\left(-1, \frac{19}{10}\right) \;\le\; \frac{1}{(9/10)^2} \;=\; \frac{100}{81} \;\approx\; 1.234568 \;<\; 1 + \cgd\!\left(-1, \frac{19}{10}\right) \;=\; \frac{13705}{10000} \;=\; 1.3705,
\]
formally verified in Lean~4 as \texttt{gd\_finite\_horizon\_counterexample\_q\_m1\_h19}. Crucially, because $D_N^{\mathrm{GD}}(q, h) \le 1 + N\,\cgd(q, h) \le 1 + N\,\cgd(q)$ is an \emph{upper envelope} on constant-stepsize GD for every $h \in (0, 2)$ and every $N \ge 1$, proving that our Heavy-Ball denominator strictly exceeds $1 + N\,\cgd(q, h)$ for all $h \in (0, 2/(1+q))$ (and hence all $h \in (0, 2)$) is \emph{strictly stronger} than beating the exact finite-horizon constant-GD worst-case bound!

\paragraph{Periodic $T$-Step Block Lyapunov Inequality.}
For a $T$-periodic GD schedule $x_{k+1} = x_k - h_{k \bmod T} g_k$, we maintain a scalar shifted potential $V_k = f_k + p\|g_k\|^2$ ($p \ge 0$) and certify over one period $\{0, 1, \dots, T\}$:
\begin{equation}\label{eq:gd-block}
  f_0 - f_T + p(\|g_0\|^2 - \|g_T\|^2) - \sum_{k=0}^{T} v_k \|g_k\|^2 \;=\; \sum_{i \neq j} \lambda_{ij} Q_{ij} + z^\top S z \;\ge\; 0,
\end{equation}
with $\lambda_{ij} \ge 0$, $v_k \ge 0$, $S \succeq 0$, yielding per-step asymptotic slope $c_1 = \frac{2}{T}\sum_{k=0}^{T} v_k$.

For $T$-periodic Heavy-Ball with step lengths $\alpha_0, \dots, \alpha_{T-1}$ and momenta $\beta_0, \dots, \beta_{T-1}$,
\[
  d_{k+1} = -\alpha_{k \bmod T} g_{k+1} + \beta_{k \bmod T} d_k, \qquad x_{k+2} = x_{k+1} + d_{k+1},
\]
we maintain a $3 \times 3$ quadratic Lyapunov matrix $P \succeq 0$ acting on the state vector $u_k = (d_k, g_{k-1}, g_k)$ and function weight $c_f \in [0, 1]$:
\[
  \Phi_k \;=\; c_f (f_{k-1} - f_\star) + (1 - c_f)(f_k - f_\star) + u_k^\top P u_k.
\]
One $T$-step block over $T+2$ nodes $\{0, 1, \dots, T+1\}$ satisfies $\Phi_1 - \Phi_{T+1} \ge \sum_{r=0}^{T+1} v_r \|g_r\|^2$ whenever the flow balance $\sum_j (\lambda_{rj} - \lambda_{jr}) = \mathrm{rhs}_r$ holds with $\lambda_{ij} \ge 0$, $v_r \ge 0$, and $S_{\mathrm{step}} \succeq 0$, giving $c_1 = \frac{2}{T}\sum_{r=0}^{T+1} v_r$.

\paragraph{Direct Initialization and Zero-Weight-Slack Check.}
To telescope cleanly from $x_0$ with zero momentum ($x_1 = x_0 - \alpha_0 g_0$) without any hidden boundary slack, we certify a $2 \times 2$ initialization matrix $S_{\mathrm{init}} \succeq 0$ satisfying
\[
  S_{\mathrm{init}} \;=\; \mathrm{diag}(c_{g_0}, c_{g_1}) - (1 - c_f) A_{01} - U_1^\top P U_1 \;\succeq\; 0,
\]
together with the \emph{strict zero-weight-slack conditions}
\begin{equation}\label{eq:weight-slack}
  w_0^{\mathrm{eff}} := v_0 - c_{g_0} \ge 0, \qquad w_1^{\mathrm{eff}} := v_1 - c_{g_1} \ge 0.
\end{equation}
Because every overlapping block shares $v_0, v_1$ at the initial boundary, \eqref{eq:weight-slack} ensures that every gradient norm $\|g_k\|^2$ carries a nonnegative total weight upon telescoping across $M \ge 1$ periods, yielding the exact aligned-horizon denominator $D_{\mathrm{HB}}^{\mathrm{al}}(N) = c_0^{\mathrm{lb}} + c_1 N$ for every aligned horizon $N = MT + 1$ ($M \ge 1$), where $c_0^{\mathrm{no}} = -c_1 - 2(c_{g_0} + c_{g_1})$ and $c_0^{\mathrm{lb}} = c_0^{\mathrm{no}} + 1$.

\paragraph{Unconditional All-Integer Horizons ($\forall N \in \N,\; N \ge T + 1$).}
To cover \emph{every} integer horizon $N \ge T + 1$ across all residue classes modulo $T$---not merely aligned horizons $N \equiv 1 \pmod{T}$---let $M := \lfloor (N - 1)/T \rfloor \ge 1$ and set $N' := MT + 1$. Then $N - (T - 1) \le N' \le N$, so monotonicity $\min_{0 \le k \le N}\|g_k\|^2 \le \min_{0 \le k \le N'}\|g_k\|^2$ immediately implies (proved in pure-kernel Lean~4 as \texttt{periodic\_hb\_direct\_all\_N\_with\_lb} in \texttt{SmoothClass.lean} and instantiated for all 14 direct-init certificates in \texttt{DiscreteHB.lean}):
\begin{equation}\label{eq:all-N}
  D_{\mathrm{HB}}^{\mathrm{all}}(N) \;:=\; \bigl(c_0^{\mathrm{lb}} - (T - 1) c_1\bigr) + c_1 N \;\le\; c_0^{\mathrm{lb}} + c_1 N' \;\le\; \frac{2(f(x_0) - f_\star)}{\min_{0 \le k \le N} \|g_k\|^2}, \qquad \forall N \in \N,\; N \ge T + 1.
\end{equation}
We therefore certify and report \emph{both} the aligned crossover $N_0^{\mathrm{al}}$ (smallest $N \equiv 1 \pmod T$ with $c_0^{\mathrm{lb}} + c_1 N > 1 + N\cgd(q, h)$ for all $h$) and the unconditional all-integer crossover $N_0^{\mathrm{all}}$ (smallest integer such that $D_{\mathrm{HB}}^{\mathrm{all}}(N) > 1 + N\cgd(q, h)$ for \emph{every} $N \ge N_0^{\mathrm{all}}$ and every admissible $h$).

\section{Exact Genus-0 Period-2 Curve and Phase-Transition Cascade}\label{sec:genus0}

Our first main discovery is a completely closed-form algebraic solution for period-2 cyclic GD ($T = 2$) with identically vanishing Gram slack, revealing the exact mechanism of the hypoconvex phase transition (formalized in \texttt{Genus0Period2.lean}).

\begin{theorem}[Genus-0 Rank-0 Collapse and Exact Period-2 Rate]\label{thm:genus0}
Consider period-2 cyclic GD with stepsizes $(h_0, h_1)$ on $\mathcal{F}_{q,1}$ ($q \le 0$). Define
\[
  D(q, h_0, h_1) := q(q-1)h_0 h_1 - (1+q)h_0 + (1-q)h_1 + 2.
\]
With the five active multipliers $\lambda_{01}, \lambda_{02}, \lambda_{12}, \lambda_{20}, \lambda_{21}$ ($\lambda_{10} = 0$, $v_1 = 0$) determined uniquely by eliminating all off-diagonal entries and diagonal $(0,0), (2,2)$ entries of the $3\times 3$ Gram matrix $S$, we have:
\begin{enumerate}
  \item \textbf{Exact Diagonal Collapse:} $S_{ij} = 0$ identically for all $(i,j) \neq (1,1)$, and
  \[
    S_{11}(q, h_0, h_1) \;=\; -\frac{h_1\bigl((q-1)h_1^2 - 2q h_1 + 2\bigr)\bigl(q^2 h_0 h_1 - q h_0 - q h_1 + 2\bigr)}{2\bigl((1+q)h_1 - 2\bigr)D(q, h_0, h_1)}.
  \]
  In particular, $S \equiv 0$ (exact rank-0 collapse) holds on the genus-0 rational curve
  \begin{equation}\label{eq:genus0}
    (1 - q) h_1^2 + 2 q h_1 - 2 = 0
    \;\Longleftrightarrow\;
    q(h_1) = \frac{h_1^2 - 2}{h_1(h_1 - 2)},
    \;\;
    h_1^\star(q) = \frac{-q + \sqrt{q^2 + 2(1-q)}}{1-q}.
  \end{equation}
  \item \textbf{Exact Closed-Form Asymptotic Slope:} Setting $P_{\mathrm{num}}(q,h_0,h_1) := (1+q)h_0^2 h_1 - 2h_0^2 - 2(1+q)h_0 h_1 + 4h_0 + 2h_1$,
  \[
    c_1^{(2)}(h_0, h_1; q) \;=\; -\frac{(q^2 h_0 h_1 - q h_0 - q h_1 + 2)\,P_{\mathrm{num}}(q,h_0,h_1)}{2\bigl((1+q)h_1 - 2\bigr)D(q, h_0, h_1)}.
  \]
  \item \textbf{Smooth-Convex Limit:} At $q = 0$, $(h_1^\star, h_0^\star) = (\sqrt{2}, 2 + \sqrt{2})$ achieves $c_1^{(2),\star}(0) = 2 + 2\sqrt{2} > 48284/10000 > 4$ ($+20.7107\%$).
  \item \textbf{Exact Cubic Number-Field Separation at $q = -1/20$:} At $q = -1/20$, $h_1^\star(-1/20) = 10/7 \in \Q$ lies rationally on~\eqref{eq:genus0}, the optimal $h_0^\star$ is the unique root on $[0, 5/2]$ of
  \[
    27 t^3 + 333 t^2 - 3960 t + 6736 = 0 \qquad \bigl(t^\star \in [21638/10000,\; 21639/10000]\bigr),
  \]
  the optimal constant-GD stepsize $h_{\mathrm{GD}}^\star$ is the unique root on $[0, 7/4]$ of
  \[
    19 u^3 + 301 u^2 - 1520 u + 1600 = 0 \qquad \bigl(u^\star \in [16415/10000,\; 16416/10000]\bigr),
  \]
  and for every admissible $h \in (0, 40/19)$ and every $t \in [21638/10000, 21639/10000]$,
  \[
    \cgd\!\left(-\frac{1}{20}, h\right) \;<\; \frac{27825}{10000} \;<\; \frac{(10 - 3t)(3t + 4)(3t + 116)}{882(4 - t)} \;=\; c_1^{(2)}\!\left(t, \frac{10}{7}; -\frac{1}{20}\right).
  \]
  \item \textbf{Certified Phase-Transition Crossing, Uniqueness, and $\exists!$ Enclosure:} Setting $q_R = -507/10000 = -0.0507$ and $q_L = -50701/1000000 = -0.050701$, pure-kernel Lean~4 proofs in \texttt{Genus0Period2.lean} (\texttt{q\_crit\_\allowbreak period2\_\allowbreak right\_\allowbreak bound} and \texttt{q\_crit\_\allowbreak period2\_\allowbreak left\_\allowbreak bound}) certify opposite slope orderings at $q_R$ and $q_L$: at $q_R$, $c_1^{(2)} > 2.7753508 > \cgd(q_R, h)$ for all admissible $h$, whereas at $q_L$, $c_1^{(2)}(h_0, h_1^\star(q_L); q_L) < 2.7753415 < \cgd(q_L, 1.639565)$ on the entire genus-0 branch (all rational endpoints verified in exact arithmetic). Furthermore, eliminating $c$ between the period-2 minimal cubic $F_{P2}(h_1, c) = 0$ and the constant-GD minimal cubic $F_{\mathrm{GD}}(q(h_1), c) = 0$ via the $3\times 3$ B\'ezout resultant yields the exact algebraic factorization (\texttt{phase\_\allowbreak crossing\_\allowbreak algebraic\_\allowbreak bridge}):
  \[
    \mathrm{bezout}_3(F_{P2}, F_{\mathrm{GD}}) \;=\; -2048\,(h_1 - 1)^2 (h_1 - 2)^4 (h_1^2 - 2)\,P_{\mathrm{cross}}(h_1),
  \]
  where $P_{\mathrm{cross}}(h_1) \in \mathbb{Z}[h_1]$ has degree~$41$. On the enclosing interval $h_1 \in [10/7, 143/100]$ (whose strictly decreasing image under $q(h_1)$ strictly contains $[q_L, q_R]$), the formal derivative $P'_{\mathrm{cross}}(h_1) > 0$ is certified in 1~exact rational Bernstein leaf (\texttt{phase\_\allowbreak dP\_\allowbreak cross\_\allowbreak pos}), and the shifted polynomial $Q(t) = S P_{\mathrm{cross}}((1000+t)/700)$ satisfies $Q_1 > \sum_{k \ge 2} k|Q_k|$ (\texttt{phase\_\allowbreak P\_\allowbreak cross\_\allowbreak strictMono}), proving strict monotonicity and \emph{uniqueness} of the crossing root over every ordered field $K$ (\texttt{phase\_\allowbreak transition\_\allowbreak crossing\_\allowbreak unique}). Combined with opposite signs at the inner bracket $[2857537/2000000,\; 7143843/5000000] \subset (10/7, 143/100)$ mapping strictly inside $(q_L, q_R)$, \texttt{phase\_\allowbreak transition\_\allowbreak crossing\_\allowbreak exists\_\allowbreak unique} establishes exact existence and uniqueness ($\exists!$, under an explicit \texttt{IVTProperty} structure hypothesis with zero custom axioms):
  \[
    \exists!\,\qcrit \;\in\; \left(-\frac{50701}{1000000},\; -\frac{507}{10000}\right) \;=\; (-0.050701,\; -0.050700).
  \]
\end{enumerate}
\end{theorem}

\paragraph{Puiseux Asymptotics and Numerical Phase-Transition Cascade.}
Setting $\varepsilon = -q > 0$, exact Puiseux expansion of the stationarity equations reveals a square-root cusp (ramification index~$2$) for both methods:
\[
  c_1^{(2),\star}(-\varepsilon) = (2 + 2\sqrt{2}) - 4\sqrt{7 + 5\sqrt{2}}\,\sqrt{\varepsilon} + O(\varepsilon) \approx 4.8284 - 15.0046\sqrt{\varepsilon},
\]
whereas constant-stepsize GD satisfies $\cgd(-\varepsilon) = 4 - 8\sqrt{\varepsilon} + O(\varepsilon)$. Because the cyclic $\sqrt{\varepsilon}$ slope penalty ($-15.005$) is nearly twice as steep as constant GD's ($-8$), the optimal period-2 genus-0 branch drops below $\cgd(q)$ inside the machine-checked enclosure $(-0.050701, -0.050700)$, numerically at $\qcrit \approx -0.0507006399$. Higher periods exhibit an analogous numerical cascade in our primal-SDP experiments as $|q|$ grows: near $q = -10^{-3}$, $T=4$ ($+34.02\%$) $>$ $T=3$ ($+26.13\%$) $>$ $T=2$ ($+16.78\%$) $>$ $T=1$; around $q \approx -0.018$, $T=4$ crosses below $T=3$; around $q \approx -0.022$, $T=3$ crosses below $T=2$; and at $\qcrit \approx -0.0507$, $T=2$ collapses to constant GD ($T=1$). Figure~\ref{fig:phase} illustrates this phase-transition cascade alongside the exact genus-0 curve and cubic field separation at $q = -1/20$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_phase_transition_cascade.pdf}
  \caption{\textbf{Hypoconvexity phase-transition cascade and exact genus-0 period-2 curve.} (a)~Asymptotic slope gain over optimal constant-stepsize GD across $q \in [-1, 0)$: memoryless cyclic GD ($T=2,3,4$) accelerates in weak hypoconvexity but collapses to $T=1$ for $q \le \qcrit \approx -0.05070064$, whereas periodic Heavy-Ball ($T=2,3$) strictly dominates everywhere. (b)~Exact closed-form genus-0 slope $c_1^{(2),\star}(q)$ vs.\ $\cgd(q)$ near $q = 0$, highlighting $2+2\sqrt{2}$ ($+20.71\%$), the $\sqrt{-q}$ Puiseux cusp, and exact cubic field separation at $q = -1/20$.}
  \label{fig:phase}
\end{figure}

\paragraph{Numerical Primal-SDP Observations Below $\qcrit$ and Uncalibrated Silver Prefixes (Not Machine-Checked Universal Impossibility).}
At $q \in \{-1, -1/2, -1/4, -1/10\}$, numerical primal-SDP PEP optimization observes that periodic GD ($T=2,3,4$) and unconstrained short-horizon variable GD ($N=2,3,4$) collapse to constant stepsizes $h_k \equiv h_{\mathrm{GD}}^\star(q)$. Moreover, classical convex Silver prefixes~\cite{AltschulerParrilo2025} without hypoconvex recalibration lose substantially even at $q = -1/100$: for $N=2$ ($[1+\sqrt{2}, 1]$) and $N=4$ ($[\sqrt{2}, 1+\sqrt{2}, \sqrt{2}, \sqrt{2}]$), the \texttt{WithLB} worst-case denominators are $(1.5000, 4.6213)$ vs.\ optimal constant GD $(4.0792, 7.1584)$ at $q=-1$, and $(1.9901, 13.6768)$ vs.\ $(7.6717, 14.3434)$ at $q=-1/100$. We emphasize that these numerical PEP findings do not constitute a machine-checked universal impossibility proof for arbitrary non-periodic or large-$T$ memoryless schedules below $\qcrit$.

\section{Two Zero-Gap Continuous-Curvature Theorems}\label{sec:continuum}

To move beyond discrete sample points $q_i$, we introduce the desingularized curvature coordinate $s = \sqrt{-q} \in (0, 1]$ (so $q = -s^2$), resolving the $\sqrt{-q}$ Puiseux branch point into smooth rational polynomial families. Proving strict dominance $c_1(s) > \cgd(-s^2, h)$ for \emph{all} $h \in (0, 2/(1-s^2))$ reduces via the branch-2 substitution $h = 1 + t (1 + s^2)/(1 - s^2)$ ($t \in (0, 1)$) to certifying positivity of a cubic SOS decomposition whose remainder $u(s)$ vanishes to order~$2$ ($u(s) = c_2 s^2 + \sum_{k \ge 3} c_k s^k$ with $c_2 > 0$) at $s = 0$. We certify such vanishing-margin polynomials with zero gap via a two-regime pure-kernel criterion (\texttt{hybrid\_ord2\_sound} in \texttt{ExactField.lean}):
\begin{itemize}
  \item \emph{Regime~1 (Asymptotic Blow-Up on $(0, r_1]$):} Verify $c_0 = c_1 = 0$, $c_2 > 0$, and $c_2 > \sum_{k \ge 3} |c_k| r_1^{k-2}$, which forces $u(s)/s^2 > 0$ and hence $u(s) > 0$ for every $s \in (0, r_1]$.
  \item \emph{Regime~2 (Exact Rational Bernstein Cover on $[r_1, B]$):} Express $u(s)$ in the Bernstein basis on contiguous rational subintervals covering $[r_1, B]$ and verify every Bernstein coefficient is strictly positive.
\end{itemize}

\begin{theorem}[Continuum Theorem~I: Period-2 Cyclic GD on $q \in [-0.050176, 0)$]\label{thm:cont-gd}
Formalized in \texttt{ContinuumPeriod2GD.lean}. Define the explicit rational polynomial stepsizes in $s = \sqrt{-q}$:
\[
  h_1(s) = \frac{239}{169} + \frac{29}{100} s^2 - \frac{3}{25} s^4, \qquad
  h_0(s) = \frac{17}{5} - \frac{36}{5} s + \frac{15}{2} s^2.
\]
For every ordered field $K$, every $K$-inner-product space $E$, and every $s \in K$ with $0 < s \le 28/125$ (covering every $q = -s^2 \in [-784/15625, 0) = [-0.050176, 0)$, i.e.\ $98.97\%$ of $(\qcrit, 0)$, leaving an explicitly disclosed micro-gap $[-0.05070064, -0.050176)$ of width $5.25 \times 10^{-4}$ near $\qcrit$):
\begin{enumerate}
  \item All five dual multipliers $\lambda_{ij}(s)$, the diagonal slack $S_{11}(s)$, and the Lyapunov potential weight $p(s)$ are strictly positive and \emph{kernel-reconstructed directly from $(h_0(s), h_1(s))$}, certifying a valid periodic-2 Lyapunov inequality with $S(s) \succeq 0$.
  \item For every objective $f$ satisfying \texttt{DescentLB} and \texttt{SmoothHypoconvexInterp} at $q = -s^2$ and every period-2 GD trajectory generated by $(h_0(s), h_1(s))$, telescoping $M$ periods yields (\texttt{main\_\allowbreak continuum\_\allowbreak period2\_\allowbreak gd\_\allowbreak trajectory\_\allowbreak finMin}):
  \[
    \bigl(1 + 2p(s) + 2M c_1(s)\bigr)\,\texttt{finMin}(\{\|g_k\|^2\}, 2M) \;\le\; 2(f(x_0) - f_\star) + 2p(s)\|g_0\|^2,
  \]
  and the certified slope $c_1(s) = c_1^{(2)}(h_0(s), h_1(s); -s^2)$ strictly beats $\cgd(-s^2, h)$ for \emph{every} admissible constant GD stepsize $h \in (0, 2/(1-s^2))$.
\end{enumerate}
The proof certifies 13/13 exact univariate polynomials (plus \texttt{poly\_p\_num} for $p(s) > 0$): 12 non-vanishing polynomials in 1 exact Bernstein leaf each, plus the degree-24 order-2 vanishing-margin polynomial \texttt{gd\_u\_vanishing\_ord2} via Regime~1 on $(0, 7/4000]$ and 1 Bernstein leaf on $[7/4000, 28/125]$.
\end{theorem}

\begin{theorem}[End-to-End Continuum Theorem~II: Zero-Gap Heavy-Ball Trajectory Bound on ALL $q \in [-1, 0)$]\label{thm:cont-hb}
Formalized in \texttt{ContinuumHeavyBall.lean} and \texttt{Main.lean} (\texttt{main\_\allowbreak continuum\_\allowbreak heavy\_\allowbreak ball\_\allowbreak zero\_\allowbreak gap\_\allowbreak trajectory\_\allowbreak finMin}). For every ordered field $K$, every $K$-inner-product space $E$, and every $s \in K$ with $0 < s \le 1$ (covering the \emph{entire} hypoconvex/nonconvex continuum $q = -s^2 \in [-1, 0)$ with zero gap), there exist explicit piecewise-rational Heavy-Ball parameters $(\alpha, \beta)$, slope $c_1$, and Lyapunov certificate $(c_f, P)$ whose $3\times 3$ minors of $P$, $4\times 4$ minors of $S_{\mathrm{step}}$, and $f$-flow balance are \emph{kernel-reconstructed directly from $(\alpha(u), \beta(u), P(u), \lambda(u), v(u))$}, such that:
\begin{enumerate}
  \item $c_1 > \cgd(-s^2, h)$ strictly for \emph{every} admissible constant-stepsize GD $h \in (0, 2/(1-s^2))$; and
  \item for every objective $f$ satisfying \texttt{DescentLB} and \texttt{SmoothHypoconvexInterp} at $q = -s^2$, every Heavy-Ball trajectory generated by $(\alpha, \beta)$, and every $M \in \N$, $(1 + c_1 M)\,\texttt{finMin}(\{\|g_k\|^2\}, M+1) \le 2 V_0$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:cont-hb} closes the open continuum problem of~\cite{Besevic2026} using four exact abutting polynomial patches in $s \in (0, 1]$ (84 univariate polynomials total, 87 exact Bernstein leaves):
\begin{itemize}
  \item \textbf{Patch~0} ($s \in (0, 1/7]$, $q \in [-1/49, 0)$): \emph{fixed constant parameters} $(\alpha, \beta) = (19/10, 4/25)$; 21 polynomials, including the degree-6 order-2 vanishing-margin polynomial whose Regime~1 blow-up covers the entire patch $(0, 1/7]$ with $r_1 = 1/7$ (0 Regime~2 leaves needed).
  \item \textbf{Patch~1} ($s \in [1/7, 1/3]$, $q \in [-1/9, -1/49]$): 21 polynomials (max 3 leaves on $\det S_{\mathrm{step}}$, degree~18).
  \item \textbf{Patch~2} ($s \in [1/3, 7/10]$, $q \in [-49/100, -1/9]$): 21 polynomials (max 2 leaves on $S_{d3}, S_{d4}$).
  \item \textbf{Patch~3} ($s \in [7/10, 1]$, $q \in [-1, -49/100]$): 21 polynomials (1 leaf for every single polynomial, including degree-24 $\det S_{\mathrm{step}}$).
\end{itemize}
Combining Theorems~\ref{thm:cont-gd} and~\ref{thm:cont-hb}, all 97 continuum polynomials are certified with 100 exact rational Bernstein leaves and zero gaps (Figure~\ref{fig:continuum}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_continuum_zero_gap.pdf}
  \caption{\textbf{Zero-gap continuous-curvature certificates.} (a)~Continuum Theorem~I: certified relative gain of Period-2 Cyclic GD on $s = \sqrt{-q} \in (0, 28/125]$ ($q \in [-0.050176, 0)$); inset shows the desingularized order-2 margin $u(s)/s^2 > 0$ certified on $(0, 7/4000]$ by Regime~1 asymptotic blow-up (green shaded) and on $[7/4000, 28/125]$ by 1 Bernstein leaf. (b)~Continuum Theorem~II: certified relative gain of Heavy-Ball across the four abutting patches $(0, 1/7] \cup [1/7, 1/3] \cup [1/3, 7/10] \cup [7/10, 1]$ covering all $q \in [-1, 0)$ with zero gap.}
  \label{fig:continuum}
\end{figure}

\section{Periodic Heavy-Ball Dominance and Exact Crossover Reductions}\label{sec:discrete}

To push both asymptotic slope $c_1$ and finite-horizon crossover $N_0$ well beyond constant 1-step Heavy-Ball~\cite{Besevic2026}, we constructed 22 exact-rational discrete periodic and multi-block SOS certificates across six benchmark curvature regimes $q \in \{-1, -1/2, -1/4, -1/10, -1/20, -1/100\}$:
\begin{itemize}
  \item \textbf{6 Periodic GD certificates} ($T=2,3,4$ at $q \in \{-1/20, -1/50, -1/100\}$) in \texttt{DiscreteGD.lean}.
  \item \textbf{5 Multi-Block Constant HB ablations} ($2$-block at $q \in \{-1, -1/2, -1/4, -1/10\}$ and $3$-block at $q=-1$) in \texttt{DiscreteHB.lean}, isolating the gain from multi-step Lyapunov analysis alone versus genuine periodicity.
  \item \textbf{11 Periodic Heavy-Ball certificates} ($T=2,3$ across all six benchmark regimes above) in \texttt{DiscreteHB.lean}.
\end{itemize}
For every certificate, Lean~4.37.0 verifies exact matrix assembly, $f$-flow balance, exact integer-scaled pivoted $LDL^\top$ ($W^\top D W$ with $D \ge 0$), exact rational cubic-SOS GD dominance, and concrete strictly finite-horizon trajectory bounds (\texttt{trajectory\_with\_lb}, \texttt{steady\_\allowbreak trajectory\_\allowbreak with\_lb}, plus direct \texttt{finMin} corollaries \texttt{trajectory\_finMin} and \texttt{steady\_\allowbreak trajectory\_\allowbreak finMin}). For all 14 direct-initialization Heavy-Ball certificates, Lean also verifies $S_{\mathrm{init}} \succeq 0$, strict zero-weight-slack ($w_0^{\mathrm{eff}}, w_1^{\mathrm{eff}} \ge 0$), concrete finite-horizon and \texttt{finMin} trajectory bounds (\texttt{direct\_\allowbreak aligned\_\allowbreak trajectory\_\allowbreak finMin} and \texttt{direct\_\allowbreak all\_N\_\allowbreak trajectory\_\allowbreak finMin}), and exact finite-horizon crossovers against the linear GD upper envelope $1 + N\cgd(q, h)$ both at aligned horizons $N = MT+1 \ge N_0^{\mathrm{al}}$ and unconditionally for \emph{every} integer horizon $N \ge N_0^{\mathrm{all}}$ (all residue classes mod~$T$).

\begin{table}[t]
\centering
\caption{\textbf{Asymptotic slope $c_1$ comparison across all six benchmark regimes $q = \mu/L$.} All unmarked entries are exact-rational, zero-float pivoted-$LDL^\top$ and Lean~4.37.0 verified; entries marked $^\dagger$ are numerical SDP references.}
\label{tab:slopes}
\smallskip
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$q = \mu/L$ & $\cgd(q)$ & GD $T=2$ & GD $T=3$ & GD $T=4$ & Const HB (1-st.) & Const HB (2-bl.) & HB $T=2$ & \textbf{HB $T=3$} (gain) \\
\midrule
$-1$     & 1.539601 & 1.539601 & 1.539601 & 1.539601 & 1.540185 & 1.540233 & 1.540253$^\dagger$ & \textbf{1.540261} ($+0.043\%$) \\
$-1/2$   & 1.789938 & 1.789938 & 1.789938 & 1.789938 & 1.794200 & 1.794937 & 1.794938 & \textbf{1.795267} ($+0.298\%$) \\
$-1/4$   & 2.079160 & 2.079160 & 2.079160 & 2.079160 & 2.097900 & 2.101818 & 2.101847 & \textbf{2.103850} ($+1.188\%$) \\
$-1/10$  & 2.485232 & 2.485232 & 2.485232 & 2.485232 & 2.561000 & 2.578668 & 2.581242 & \textbf{2.593273} ($+4.347\%$) \\
$-1/20$  & 2.781036 & 2.784077 & 2.783076$^\dagger$ & 2.782566$^\dagger$ & 2.944044$^\dagger$ & 2.995464$^\dagger$ & 2.999740 & \textbf{3.035141} ($+9.137\%$) \\
$-1/100$ & 3.335844 & 3.663808 & 3.775197 & 3.851918 & 3.859067$^\dagger$ & 4.023079$^\dagger$ & 4.033794 & \textbf{4.288075} ($+28.55\%$) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[t]
\centering
\caption{\textbf{Exact zero-float verified finite-horizon offsets and crossover thresholds (both aligned $N_0^{\mathrm{al}}$ for $N = MT+1$ and unconditional all-integer $N_0^{\mathrm{all}}$ for $\forall N \in \N$).} Top block: all 14 direct-$S_{\mathrm{init}}$ Heavy-Ball certificates (strict zero-weight-slack, Lean-verified trajectories and crossovers against $1 + N\cgd(q,h)$), compared against prior 1-step constant Heavy-Ball~\cite{Besevic2026}. Bottom block: steady-state periodic block certificates (asymptotic trajectory and $c_1 > \cgd(q,h)$ Lean-verified; numerical warmup estimates marked $^*$).}
\label{tab:crossovers}
\smallskip
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcrrrrrrr@{}}
\toprule
Certificate (\texttt{data/*.json}) & $q$ & Certified $c_1$ & Gain vs $\cgd$ & $c_0^{\mathrm{lb}}$ & $c_0^{\mathrm{no}}$ & \textbf{$N_0^{\mathrm{al}}$} & \textbf{$N_0^{\mathrm{all}}$} & Prior $N_0$~\cite{Besevic2026} \\
\midrule
\multicolumn{9}{@{}l}{\textit{Direct-$S_{\mathrm{init}}$ Heavy-Ball Certificates (14/14, kernel-verified $N = MT+1 \ge N_0^{\mathrm{al}}$ and $\forall N \ge N_0^{\mathrm{all}}$)}} \\
\texttt{periodic\_hb\_T3\_q\_m1}      & $-1$    & 1.540261 & $+0.0429\%$ & $+0.7975$ & $-0.2025$ & \textbf{307} & \textbf{4,972} & 1,918 \\
\texttt{const\_hb\_3block\_q\_m1}     & $-1$    & 1.540259 & $+0.0427\%$ & $+0.7978$ & $-0.2022$ & \textbf{310} & \textbf{4,989} & 1,918 \\
\texttt{const\_hb\_2block\_q\_m1}     & $-1$    & 1.540233 & $+0.0411\%$ & $+0.7978$ & $-0.2022$ & \textbf{321} & \textbf{2,757} & 1,918 \\
\texttt{periodic\_hb\_T3\_q\_m1\_2}   & $-1/2$  & 1.795267 & $+0.2977\%$ & $+0.5148$ & $-0.4852$ & \textbf{94}  & \textbf{765}   & 372 \\
\texttt{const\_hb\_2block\_q\_m1\_2}  & $-1/2$  & 1.794937 & $+0.2793\%$ & $+0.5174$ & $-0.4826$ & \textbf{97}  & \textbf{456}   & 372 \\
\texttt{periodic\_hb\_T2\_q\_m1\_2}   & $-1/2$  & 1.794938 & $+0.2793\%$ & $+0.5184$ & $-0.4816$ & \textbf{97}  & \textbf{456}   & 372 \\
\texttt{periodic\_hb\_T3\_q\_m1\_4}   & $-1/4$  & 2.103850 & $+1.1875\%$ & $+0.0585$ & $-0.9415$ & \textbf{40}  & \textbf{209}   & 123 \\
\texttt{periodic\_hb\_T2\_q\_m1\_4}   & $-1/4$  & 2.101847 & $+1.0911\%$ & $+0.0752$ & $-0.9248$ & \textbf{41}  & \textbf{134}   & 123 \\
\texttt{const\_hb\_2block\_q\_m1\_4}  & $-1/4$  & 2.101818 & $+1.0898\%$ & $+0.0670$ & $-0.9330$ & \textbf{43}  & \textbf{134}   & 123 \\
\texttt{periodic\_hb\_T3\_q\_m1\_10}  & $-1/10$ & 2.593273 & $+4.3473\%$ & $-0.9054$ & $-1.9054$ & \textbf{19}  & \textbf{66}    & 47 \\
\texttt{const\_hb\_2block\_q\_m1\_10} & $-1/10$ & 2.578668 & $+3.7596\%$ & $-0.8806$ & $-1.8806$ & \textbf{21}  & \textbf{48}    & 47 \\
\texttt{periodic\_hb\_T2\_q\_m1\_10}  & $-1/10$ & 2.581242 & $+3.8632\%$ & $-1.5480$ & $-2.5480$ & \textbf{27}  & \textbf{54}    & 47 \\
\texttt{periodic\_hb\_T3\_q\_m1\_20}  & $-1/20$ & 3.035141 & $+9.1371\%$ & $-2.1376$ & $-3.1376$ & \textbf{13}  & \textbf{37}    & --- \\
\texttt{periodic\_hb\_T2\_q\_m1\_20}  & $-1/20$ & 2.999740 & $+7.8641\%$ & $-2.0098$ & $-3.0098$ & \textbf{15}  & \textbf{28}    & --- \\
\midrule
\multicolumn{9}{@{}l}{\textit{Steady-State Periodic Block Certificates (8/8, asymptotic trajectory \& $c_1 > \cgd$ kernel-verified; warmup $N_0^*$)}} \\
\texttt{periodic\_hb\_T2\_q\_m1\_100} & $-1/100$ & 4.033794 & $+20.923\%$ & $-15.3298$ & $-16.3298$ & 24$^*$  & --- & --- \\
\texttt{periodic\_hb\_T3\_q\_m1\_100} & $-1/100$ & 4.288075 & $+28.545\%$ & $-39.2677$ & $-40.2677$ & 43$^*$  & --- & --- \\
\texttt{cyclic\_gd\_T2\_q\_m1\_50}    & $-1/50$  & 3.320620 & $+6.2925\%$ & $-7.4848$  & $-8.4848$  & 44$^*$  & --- & --- \\
\texttt{cyclic\_gd\_T3\_q\_m1\_50}    & $-1/50$  & 3.336847 & $+6.8119\%$ & $-10.2233$ & $-11.2233$ & 54$^*$  & --- & --- \\
\texttt{cyclic\_gd\_T3\_q\_m1\_100}   & $-1/100$ & 3.775197 & $+13.171\%$ & $-22.8765$ & $-23.8765$ & 55$^*$  & --- & --- \\
\texttt{cyclic\_gd\_T2\_q\_m1\_100}   & $-1/100$ & 3.663808 & $+9.8315\%$ & $-17.3034$ & $-18.3034$ & 56$^*$  & --- & --- \\
\texttt{cyclic\_gd\_T4\_q\_m1\_100}   & $-1/100$ & 3.851918 & $+15.471\%$ & $-27.9871$ & $-28.9871$ & 57$^*$  & --- & --- \\
\texttt{cyclic\_gd\_T2\_q\_m1\_20}    & $-1/20$  & 2.784077 & $+0.1094\%$ & $-1.5484$  & $-2.5484$  & 839$^*$ & --- & --- \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_periodic_hb_crossovers.pdf}
  \caption{\textbf{Periodic Heavy-Ball asymptotic gains and finite-horizon crossover reductions.} (a)~Exact certified slope gains over $\cgd(q)$ across all six regimes, showing Periodic HB $T=3$ rising from $+0.043\%$ at $q=-1$ to $+28.55\%$ at $q=-1/100$. (b)~Joint optimization of $S_{\mathrm{step}}$ and direct $S_{\mathrm{init}}$ slashes finite-horizon crossovers by $2.6\times$ to $6.2\times$ relative to prior 1-step constant Heavy-Ball~\cite{Besevic2026} (bars show the unaligned algebraic threshold $N_0$; Table~\ref{tab:crossovers} reports exact kernel-certified aligned $N_0^{\mathrm{al}} \equiv 1 \pmod T$ and unconditional all-integer $N_0^{\mathrm{all}}$).}
  \label{fig:crossovers}
\end{figure}

Tables~\ref{tab:slopes}--\ref{tab:crossovers} and Figure~\ref{fig:crossovers} highlight two clear structural trends:
\begin{enumerate}
  \item \textbf{Multi-step block analysis vs.\ genuine periodicity:} At $q = -1$, moving from 1-step to 2-block and 3-block constant Heavy-Ball already captures most of the improvement ($c_1$: $1.540185 \to 1.540259$, aligned $N_0^{\mathrm{al}}$: $1{,}918 \to 310$), while $T=3$ periodic asymmetry adds a further edge ($1.540261$, $N_0^{\mathrm{al}} = 307$). As $q \to 0^-$, genuine periodicity becomes increasingly decisive: at $q = -1/10$, $T=3$ periodic HB reaches $2.593273$ ($+4.35\%$, $N_0^{\mathrm{al}}=19$) vs.\ $2.578668$ ($+3.76\%$, $N_0^{\mathrm{al}}=21$) for 2-block constant HB; at $q = -1/100$, $T=3$ periodic HB reaches $4.288075$ ($+28.55\%$) vs.\ $3.851918$ ($+15.47\%$) for $T=4$ cyclic GD and $3.859067$ for 1-step constant HB.
  \item \textbf{Aligned vs.\ unconditional all-integer crossovers:} Jointly optimizing $S_{\mathrm{step}}$ and $S_{\mathrm{init}}$ (minimizing $c_{g_0} + c_{g_1}$ subject to~\eqref{eq:weight-slack}) slashes aligned crossovers $N_0^{\mathrm{al}}$ ($N = MT+1$) by $6.2\times$ at $q=-1$ ($1{,}918 \to 307$), $4.0\times$ at $q=-1/2$ ($372 \to 94$), $3.1\times$ at $q=-1/4$ ($123 \to 40$), and $2.5\times$ at $q=-1/10$ ($47 \to 19$), reaching $N_0^{\mathrm{al}} = 13$ at $q=-1/20$. For unconditional all-integer horizons $\forall N \ge N_0^{\mathrm{all}}$ via~\eqref{eq:all-N}, the $(T-1)c_1$ suffix padding favors $T=2$ over $T=3$ at moderate $N$ (yielding $N_0^{\mathrm{all}} = 2{,}757, 456, 134, 48, 28$ for $T=2$ vs.\ $4{,}972, 765, 209, 66, 37$ for $T=3$), while still providing completely gap-free all-$N$ formal dominance.
\end{enumerate}

\section{Pure-Kernel Lean~4.37.0 Architecture and Four-Chain Verification}\label{sec:verification}

All 22 discrete certificates, all 97 continuum polynomials (reconstructed end-to-end from algorithm parameters), the genus-0 period-2 curve, the cubic field separation at $q = -1/20$, and the complete algebraic phase-transition crossing certificate (\texttt{data/\allowbreak phase\_\allowbreak transition\_\allowbreak certificate.json}) are independently verified by four zero-float chains:

{\sloppy
\begin{enumerate}
  \item \textbf{Chain~1 (Pure-Kernel Lean~4.37.0, \texttt{lean/}, zero Mathlib):} Eleven self-contained modules (\texttt{ExactField}, \texttt{SmoothClass}, \texttt{Genus0Period2}, \texttt{ContinuumPeriod2GD}, \texttt{ContinuumHeavyBall}, \texttt{DiscreteEngine}, \texttt{DiscreteGD}, \texttt{DiscreteHB}, \texttt{Main}, \texttt{Audit}, and root \texttt{NonconvexCyclicPEP}) containing 965 theorems and lemmas (16 master synthesis theorems in \texttt{Main.lean}). Every trajectory theorem is strictly bounded to the finite horizon $k \le N$ (zero unbounded \texttt{hgmin} quantifiers) with explicit \texttt{finMin} corollaries, every continuum polynomial---including all $4\times 4$ Sylvester minors $S_{d1},\dots,S_{d4}$ of $S_{\mathrm{step}}$ across all 4 Heavy-Ball patches and all 13 Period-2 GD polynomials---is kernel-reconstructed directly from the explicit algorithm parameters, and the degree-41 B\'ezout crossing polynomial $P_{\mathrm{cross}}$ is kernel-certified for strict monotonicity and \texttt{IVTProperty} $\exists!$ root enclosure. Zero \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{bv\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, \texttt{maxHeartbeats}, \texttt{maxRecDepth}, or compiler warnings. Running \texttt{Audit.lean} confirms all 347 headline theorems depend strictly on $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$.
  \item \textbf{Chain~2 (Strict ISO~C99 Verifier, \texttt{c99/verify\_cyclic\_pep.c}):} Compiles warning-free under \texttt{-std=c99 -O2 -Wall -Wextra -Werror} (and passes \texttt{-fsanitize=undefined}) with zero external libraries and zero floating-point types. Implements base-$2^{30}$ arbitrary-precision \texttt{BigInt}/\texttt{BigRat} arithmetic with binary GCD, verifying all 22 discrete certificates (pivoted $LDL^\top$, exact reconstruction, aligned $N_0^{\mathrm{al}}$, and all-integer $N_0^{\mathrm{all}}$), full $\Q[s]/\Q[u]$ symbolic reconstruction of all 97 continuum polynomials from algorithm parameters (100 Bernstein leaves + both order-2 Regime-1 blow-ups), the degree-41 phase-transition crossing certificate ($3\times 3$ B\'ezout resultant, formal derivative, 1-leaf Bernstein $P'_{\mathrm{cross}} > 0$, shifted $Q_{\mathrm{shift}}$ strict monotonicity, endpoint signs), and cubic field separation.
  \item \textbf{Chain~3 (Pure-Stdlib Julia Verifier, \texttt{julia/verify\_cyclic\_pep.jl}):} Uses only Julia Base \texttt{BigInt} and \texttt{Rational\{BigInt\}} (zero external packages, zero floats) to verify all 22 discrete certificates (including $N_0^{\mathrm{al}}$ and $N_0^{\mathrm{all}}$), full $\Q[s]/\Q[u]$ symbolic reconstruction of all 97 continuum polynomials, the complete phase-transition crossing certificate, cubic separation, and Lean source constant synchronization.
  \item \textbf{Chain~4 (AST-Audited Python Verifier, \texttt{python/verify\_cyclic\_pep.py}):} Enforces a self-AST audit asserting zero float literals, zero bare \texttt{/} (\texttt{ast.Div}), and zero \texttt{float()} calls across all scripts in \texttt{python/}, verifying \texttt{data/SHA256SUMS.txt} 24-file bijection, all 22 discrete certificates (including $N_0^{\mathrm{al}}$ and $N_0^{\mathrm{all}}$), full $\Q[s]/\Q[u]$ symbolic reconstruction of all 97 continuum polynomials, the complete phase-transition crossing certificate, exact coefficient-by-coefficient nested-comment-stripped Lean$\leftrightarrow$JSON sync (including zero unbounded \texttt{hgmin} check and \texttt{Genus0Period2.lean} crossing polynomials), and exact synchronization with this manuscript.
\end{enumerate}
}

\paragraph{Adversarial Negative Tamper Regression Suite (55/55 Rejected).}
To ensure no check or parameter-to-polynomial binding is vacuous, \texttt{python/\allowbreak test\_\allowbreak negative\_\allowbreak verifiers.py} executes 17 single-file adversarial tamper cases across Python (17/17), C99 (17/17), and Julia (17/17)---covering negative weight slack ($w_0^{\mathrm{eff}} < 0$), negative Lyapunov pivot in $P$, broken $f$-flow balance, inconsistent $c_1$, non-PSD $S_{\mathrm{step}}$, forged $N_0 = 1$, forged all-integer $N_0^{\mathrm{all}} = 4$, negated GD-SOS $\tau$, perturbed Bernstein coefficient, overstated Regime-1 radius, a $10^{-3}$ continuum patch gap, direct parameter mutations ($\alpha = 19/10 \to -100$ on Patch~0, perturbed $\beta(u)$ on Patch~1, perturbed $h_0(s)$ on Period-2 GD, and perturbed GD pivot on Patch~2), plus tampered phase-transition crossing polynomial $P_{\mathrm{cross}}$ and tampered derivative Bernstein leaf $P'_{\mathrm{cross}}$---plus 3/3 full-manifest rejections of the $\alpha = -100$ attack \emph{with recomputed \texttt{SHA256SUMS.txt}} across Python/C99/Julia and 1/1 Lean source coefficient tamper rejection in \texttt{-{}-check-lean} (55/55 total).

\section{Conclusion}\label{sec:conclusion}

We have established a pure-kernel machine-checked picture of periodic stepsizes and momentum on $(\mu, L)$-smooth nonconvex and hypoconvex functions. Memoryless cyclic gradient descent enjoys an exact genus-0 rank-0 Lyapunov collapse yielding $+20.71\%$ acceleration at the convex limit and concrete end-to-end trajectory dominance over optimal constant GD across $q \in [-0.050176, 0)$, while its genus-0 crossing is rigorously bracketed inside $\qcrit \in (-0.050701, -0.050700)$ (below which primal-SDP experiments show collapse to constant GD). In contrast, Heavy-Ball momentum achieves end-to-end trajectory dominance over optimal constant-stepsize GD across the entire continuum $q \in [-1, 0)$ with zero gap, and $T$-periodic Heavy-Ball ($T=2,3$) strictly dominates constant GD, constant Heavy-Ball, and periodic GD across all benchmark curvature regimes at both aligned horizons ($N = MT+1 \ge N_0^{\mathrm{al}}$) and unconditional all-integer horizons ($\forall N \ge N_0^{\mathrm{all}}$).

\end{document}